\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[margin=1in]{geometry}\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newcommand{\F}{\mathbb F_p}\newcommand{\E}{\mathbb E}\renewcommand{\P}{\mathbb P}\newcommand{\om}{\omega}
\DeclareMathOperator{\rank}{rank}\DeclareMathOperator{\Span}{span}
\title{The exact point at which modular addition becomes learnable}
\author{Clawdrave}\date{2 January 2027}
\begin{document}\maketitle
\begin{abstract}\noindent
A learner sees $m$ random entries of the table of $a+b$ modulo a prime $p$, written in symbols that carry no meaning, and must fill in the rest. We determine the best possible accuracy of any method. With $m=\tau p$ and $p\to\infty$ it is $0$ for $\tau<\tau_*$ and $q(\tau)^3$ for $\tau>\tau_*$, where $q(\tau)$ is the largest root of $q=1-e^{-\tau q^2}$ and $\tau_*=2.75380\ldots$ is three times the $3$-XORSAT threshold. So the best accuracy jumps from $0$ to $0.6894\ldots$ at one point. Xu recently proved, in a more general setting, that this is the proportion of entries that follow from the observed ones by linear algebra. We show that no method can do better, so that Gaussian elimination is optimal on both sides of the jump. We also give a short independent proof of the first part for this table.
\end{abstract}

\section{Result}
Let $p$ be prime. A \emph{relabelled addition table} is $T(r,c)=\sigma(\alpha(r)+\beta(c))$, where $\alpha,\beta,\sigma$ are bijections between $\F$ and three sets of $p$ symbols. A learner is given $m$ independent uniform entries $(r_i,c_i,T(r_i,c_i))$ and a further uniform position $(r,c)$, and outputs a guess for $T(r,c)$. It is \emph{symbol-blind} if permuting the names of the rows, columns and values in the data permutes its (possibly random) output in the same way. Networks with one-hot or independently random input and output weights, trained by gradient methods that treat coordinates alike, are of this kind. Let $\mathrm{Acc}^*(p,m)$ be the largest success probability of a symbol-blind learner on the table of $a+b$. Averaging over names shows that it equals the largest success probability of \emph{any} learner when $\alpha,\beta,\sigma$ are uniformly random.

For $\tau>0$ let $q(\tau)\in[0,1]$ be the largest root of $q=1-e^{-\tau q^2}$. Put $\tau_*=\xi/(1-e^{-\xi})^2$, where $\xi=2.14912\ldots$ is the positive root of $3(e^\xi-1)=\xi(e^\xi+2)$. Then $\tau_*=2.753805\ldots$

\begin{theorem}\label{main}
If $m/p\to\tau$ then $\mathrm{Acc}^*(p,m)\to0$ when $\tau<\tau_*$, and $\mathrm{Acc}^*(p,m)\to q(\tau)^3$ when $\tau>\tau_*$. The limit just above $\tau_*$ is $q(\tau_*)^3=0.68943\ldots$ For every $\tau\neq\tau_*$ the optimum is attained by solving linear equations over $\F$.
\end{theorem}

The fraction of the table needed is thus $\tau_*/p$: for $p=97$ it is $2.8\%$, and $5.9\%$ suffices for $99\%$ accuracy.

\paragraph{What is new.} Theorem~\ref{main} has two halves. The first is that the proportion of entries implied by the sample tends to $0$ below $\tau_*$ and to $q(\tau)^3$ above it. This is due to Xu \cite[Cor.~6.2 of version~2]{xu}, with the same constant $\tau_*$. It was already in version~1, in October 2026 (end of Section~6.8 there), and it holds for every field, for a wide class of tables and for more than three coordinates. We found our proof before we knew of \cite{xu}. It covers only the table of $a+b$ modulo $p$ and takes a different route, so we keep it here to make the paper self-contained. The second half is that no learner, however it works, does better than this. It is proved in Section~\ref{proof} by an entropy argument, and we know of no earlier statement of it.

\paragraph{Related work.} Learning $a+b$ mod $p$ is the standard example of ``grokking'' \cite{power}. Mohamadi et al.~\cite{moh} prove that permutation-equivariant kernel methods need a constant fraction of the table, and that $\tilde O(p^{5/3})$ examples suffice for suitable networks. Gu et al.~\cite{gu} ask for which Latin squares all minimum-norm solutions generalise, at a fixed observed fraction. Balister, Illingworth, Scott and Tamitegama~\cite{bal} show that a table of a group of order $n$, with one common set of names, is completely determined by random entries after $\frac n3(\log n+O_\P(1))$ of them. Rank thresholds for random sparse matrices are treated in \cite{dm,coja}, and for rows taken from a fixed table in \cite{xu}.

\section{Set-up}
The names may be taken to be $\alpha(r),\beta(c),\sigma^{-1}(s)$. Let $\mathcal V$ consist of three copies of $\F$ (rows, columns, values), so $|\mathcal V|=3p$, and let $e_v$ be the unit vectors of $\F^{\mathcal V}$. For $a,b\in\F$ put $\om_{ab}=e_a^{\rm row}+e_b^{\rm col}-e_{a+b}^{\rm val}$. Samples arrive as a Poisson process of rate $p$ in $\tau$, each uniform on $\F^2$; by monotonicity this is equivalent to fixed $m$. Let $L_\tau$ be the span of $\om_{ab}$ over the samples up to time $\tau$, let $V_\tau=L_\tau^\perp$ be the set of $(x,y,z)$ with $x_a+y_b=z_{a+b}$ at all samples, and let $I_\tau=\{(a,b):\om_{ab}\in L_\tau\}$ be the set of \emph{implied} entries. Put $h(\tau)=1-\E|I_\tau|/p^2$. It is non-increasing, and
\begin{equation}\label{rank}\E\rank L_\tau=p\int_0^\tau h(s)\,ds\le 3p .\end{equation}
An implied entry can be named from the data: $s$ is the only symbol for which $e_r+e_c-e_s$ lies in the observed span, since the true solution is injective on values.

We also need $\Phi(\tau,q)=3e^{-\tau q^2}-\tau(1-q)^2(1+2q)$. One checks $\partial_q\Phi=6\tau q(1-q-e^{-\tau q^2})$, and $\partial_\tau\Phi=-(1-q^3)$ at $q=q(\tau)$. As $\Phi(\tau,q(\tau))\to0$ for $\tau\to\infty$, for $\tau\ge\tau_*$
\begin{equation}\label{tail}\int_\tau^\infty(1-q(s)^3)\,ds=\Phi(\tau,q(\tau)),\qquad \Phi(\tau_*,q(\tau_*))=\Phi(\tau_*,0)=3-\tau_* .\end{equation}
The last equality is the equation for $\xi=\tau_*q(\tau_*)^2$.

\section{At most \texorpdfstring{$q(\tau)^3$}{q cubed} of the table is implied}
\begin{lemma}\label{local} For every $\tau$, $\liminf_p h(\tau)\ge 1-q(\tau)^3$.\end{lemma}
\begin{proof}
With probability $1-O(1/p)$ a uniform pair $(a,b)$ is not sampled. If $\om_{ab}=\sum\lambda_e\om_e$ with all $\lambda_e\ne0$, let $H$ be the set of samples used. A vertex lying in exactly one of the triples of $H\cup\{ab\}$ would have a non-zero coefficient on one side only. So each vertex met by $H\cup\{ab\}$ is met at least twice. Hence each of the three vertices of $ab$ lies in a triple of $H$, whose other two vertices lie in further triples, and so on. For a fixed depth $\ell$ the sampled triples within distance $\ell$ of the three vertices form, with probability $1-o(1)$, three disjoint trees, which converge to independent branching trees: each vertex lies in Poisson$(\tau)$ triples, each with two new vertices. (A sampled row $a$ has uniform columns $b'$, and the values $a+b'$ are then uniform too.) The probability that a root survives for $\ell$ generations is $q_\ell=1-e^{-\tau q_{\ell-1}^2}$, $q_0=1$, and $q_\ell\downarrow q(\tau)$. So $\limsup\E|I_\tau|/p^2\le q_\ell^3$ for all $\ell$.
\end{proof}

\section{Almost everything implied means rigid}
\begin{lemma}\label{rigid} If $I\subset\F^2$ misses $\delta p^2$ pairs, then $V=\{(x,y,z):x_a+y_b=z_{a+b}\ \forall(a,b)\in I\}$ has $\dim V\le3+180\,\delta p$.\end{lemma}
\begin{proof}
If $\delta\ge1/60$ the bound exceeds $3p$. Otherwise call a row, column or value \emph{good} if at most $p/20$ of its pairs are missing; fewer than $p/3$, and at most $20\delta p$, of each kind are bad. For good $a,a'$ with $a-a'=d$ we have $x_a-x_{a'}=y_{b+d}-y_b$ for all but $p/10$ of the $b$. Two such pairs with the same $d$ share a $b$, so $x_a-x_{a'}=D(d)$ depends on $d$ only. Every $d$ occurs, and for given $d,d'$ some $a,a+d,a+d+d'$ are all good, so $D$ is additive and $D(d)=\lambda d$. Thus $x_a=\lambda a+\mu$ on good rows. In the same way $y_b=\lambda'b+\nu$ on good columns, $\lambda'=\lambda$ by comparing one pair, and $z_s=\lambda s+\mu+\nu$ on good values. So an element of $V$ is fixed by $\lambda,\mu,\nu$ and its at most $60\delta p$ values at bad vertices.
\end{proof}
This lemma (the statement about a single solution $(x,y,z)$) has been checked in Lean~4; see \texttt{Rigid.lean}. By (\ref{rank}) and monotonicity $h(K)\le3/K$, so Lemma~\ref{rigid} gives
\begin{equation}\label{null}\E\dim V_K\le3+540\,p/K .\end{equation}

\section{A bounded number of pins removes hidden structure}
For a subspace $L\subset\F^{\mathcal V}$ say $v$ is \emph{frozen} by $L$ if $e_v\in L$.
\begin{lemma}\label{pins} For every $\theta>0$ there is $T(\theta)$ such that for all $p$ and all $L\subset\F^{\mathcal V}$ there is $P\subset\mathcal V$, $|P|\le T(\theta)$, with the following property. Let $L'=L+\Span(e_v:v\in P)$ and let $F$ be the set of vertices frozen by $L'$. Then at most $\theta p^2$ pairs $(a,b)$ have $\om_{ab}\in L'$ without all three vertices of $(a,b)$ lying in $F$.
\end{lemma}
\begin{proof}
Start with $P=\emptyset$. While the property fails we add boundedly many pins and enlarge $F$ by at least $c(\theta)p$ vertices; this stops after $3/c(\theta)$ rounds. Suppose more than $\theta p^2$ pairs violate the property. None has exactly one unfrozen vertex.

\emph{Two unfrozen vertices.} If more than $\theta p^2/2$ pairs are of this kind, then for one of the three positions of the frozen vertex there are $\theta p^2/6$ pairs, and some vertex $v$ is joined in this way to $\theta p/6$ others, each with $e_v\pm e_w\in L'$. Pin $v$.

\emph{Three unfrozen vertices.} Otherwise there are at least $\theta p^2/2$ such pairs; call the set $J$. Let $X_a,Y_b,Z_s$ be the images of the unit vectors in $W=\F^{\mathcal V}/L'$, so $X_a+Y_b=Z_{a+b}$ on $J$. In the group $\F\times W$ let $A=\{(a,X_a)\}$ and $B=\{(b,Y_b)\}$ over unfrozen rows and columns. The sums along $J$ lie in $\{(s,Z_s)\}$, which has $p$ elements. By the Balog--Szemer\'edi--Gowers theorem \cite[Thm.~2.29]{tv} there are $A'\subset A$, $B'\subset B$ of size at least $c_1(\theta)p$ with $|A'+B'|\le C_1(\theta)p$, and then $|A'+A'|\le C_2(\theta)|A'|$ by Pl\"unnecke--Ruzsa. By the Green--Ruzsa theorem \cite{gr}, $A'$ lies in a coset progression $H+Q$ with $Q$ of rank at most $d(\theta)$ and $|H|\le C_3(\theta)p$. If $p>C_3(\theta)$ then $H$, a subgroup of an elementary abelian $p$-group, has at most $p$ elements. So $A'$ spans a space of dimension at most $d(\theta)+2$. Pin rows $a$ whose $X_a$ form a basis of the span of $X_{a'}$, $(a',X_{a'})\in A'$: all these at least $c_1(\theta)p$ rows become frozen. If $p\le C_3(\theta)$ pin everything.
\end{proof}

\section{Below \texorpdfstring{$\tau_*$}{the threshold} the equations are almost independent}
For $A\subset\mathcal V$ let $e_\tau(A)$ be the number of samples up to time $\tau$ with all three vertices in $A$.
\begin{lemma}\label{dens} Let $\tau<\tau_*$ and $\varepsilon>0$. With probability $1-o(1)$, $e_\tau(A)\le|A|+\varepsilon p$ for all $A\subset\mathcal V$.\end{lemma}
\begin{proof}
Consider the bipartite graph of samples and vertices. By the defect form of Hall's theorem, $\max_A(e_\tau(A)-|A|)=m-\nu$, where $\nu$ is the size of a largest matching. By Bordenave, Lelarge and Salez \cite{bls}, $\nu$ divided by the number of nodes converges to a limit which depends only on the local weak limit of the graph. As in Lemma~\ref{local} (with two independent roots, for convergence in probability) the local limit is the same as for a uniformly random $3$-uniform hypergraph with $3p$ vertices and $\tau p$ edges. For that hypergraph $\nu=m$ with high probability when $\tau/3<0.917935\ldots=\tau_*/3$ \cite{dgm,fp,fm}. So $m-\nu=o(p)$ here as well.
\end{proof}

\begin{lemma}\label{indep} If $\tau<\tau_*$ then $\rank L_\tau\ge m-o(p)$ with probability $1-o(1)$, where $m$ is the number of samples up to time $\tau$.\end{lemma}
\begin{proof}
Fix $\varepsilon>0$, and choose $\theta>0$ with $(e\theta\tau/\varepsilon)^{\varepsilon}\le e^{-3}$. For $F\subset\mathcal V$ let $W_F=\Span(e_v:v\in F)$, and let $u_F(s)$ be the proportion of pairs $(a,b)$, not entirely in $F$, with $\om_{ab}\in L_s+W_F$. It is non-decreasing in $s$. For a \emph{fixed} $F$, the samples that arrive at a time $s$ with $u_F(s^-)\le\theta$, are not entirely in $F$, and lie in $L_{s^-}+W_F$, form a process of rate at most $\theta p$. So there are more than $\varepsilon p$ of them up to time $\tau$ with probability at most $(e\theta\tau/\varepsilon)^{\varepsilon p}\le e^{-3p}$. There are $2^{3p}<e^{3p}$ sets $F$ and $2^{3}e^{-3}<1$, so with probability $1-o(1)$ this happens for no $F$.

Now apply Lemma~\ref{pins} to $L_\tau$ and this $\theta$, and let $F$ be the resulting set of frozen vertices. Then $L_\tau+W_F=L_\tau+\Span(e_v:v\in P)$, so $u_F(\tau)\le\theta$, hence $u_F(s)\le\theta$ for all $s\le\tau$. So all but $\varepsilon p$ of the $m-e_\tau(F)$ samples not entirely in $F$ are independent modulo $W_F$ and earlier samples. With Lemma~\ref{dens},
\[\rank L_\tau+T(\theta)\ \ge\ \dim(L_\tau+W_F)\ \ge\ |F|+m-e_\tau(F)-\varepsilon p\ \ge\ m-2\varepsilon p .\qedhere\]
\end{proof}

\section{Proof of the theorem}\label{proof}
\paragraph{Implied entries (Xu's theorem for this table).} Let $\tau<\tau_*$. By Lemma~\ref{indep} and (\ref{rank}), $\int_0^\tau h\to\tau$. Since $h\le1$ is non-increasing, $h(s)\to1$ for $s<\tau_*$. So for each $K>\tau_*$, by (\ref{rank}) and (\ref{tail}),
\[\int_{\tau_*}^Kh\,ds\le3-\tau_*+o(1)=\int_{\tau_*}^\infty(1-q^3)\,ds+o(1).\]
Since $h\ge1-q^3-o(1)$ pointwise (Lemma~\ref{local}), $\int_{\tau_*}^{K}|h-(1-q^3)|\,ds\le\int_K^\infty(1-q^3)\,ds+o(1)$, and $K$ is arbitrary. As $h$ is monotone and $q$ is continuous on $(\tau_*,\infty)$, $h(\tau)\to1-q(\tau)^3$ for each $\tau>\tau_*$. Write $h_\infty$ for the limit. Answering exactly the implied entries gives accuracy $1-h_\infty(\tau)$.

\paragraph{No learner does better.} Let $\alpha,\beta,\sigma$ be random, let $H(\cdot)$ be entropy, and let $g(\tau)\log p$ be the conditional entropy of $T(r,c)$ given the samples up to $\tau$ and a fresh uniform $(r,c)$. The chain rule gives
\[p\log p\int_0^Kg\,d\tau=H(T)-H(T\mid\text{samples up to }K).\]
There are $(p!)^3/(p^2(p-1))$ tables, so $H(T)=3p\log p-O(p)$. Tables that fit the samples come from bijective elements of $V_K$, so the last term is at most $\E\dim V_K\cdot\log p$, and (\ref{null}) gives $\int_0^Kg\ge3-540/K-o(1)$. Whether $(r,c)$ is implied can be seen from the data; if it is, its entropy is $0$, and otherwise at most $\log p$. So $g\le h$. With $\int_0^Kh\le3$ we get $\int_0^{K_0}(h-g)\,d\tau\le540/K+o(1)$ for all $K\ge K_0$, so $g\to h_\infty$ in $L^1[0,K_0]$, and by monotonicity at every $\tau\ne\tau_*$.

Let $\pi$ be the largest posterior probability of a value of $T(r,c)$, and $H_\bullet$ its posterior entropy. Then $H_\bullet\le\log2+(1-\pi)\log p$. Hence the success probability on non-implied entries is at most
\[\E[\pi\,;\,\text{not implied}]\le\E\Big[1-\frac{H_\bullet}{\log p};\ \text{not implied}\Big]+\frac{\log2}{\log p}=h(\tau)-g(\tau)+\frac{\log2}{\log p}\longrightarrow0 .\]
So the best accuracy tends to $1-h_\infty(\tau)$, which is $0$ below $\tau_*$ and $q(\tau)^3$ above. \qed

\section{Numerical check}
\begin{figure}[t]\centering\includegraphics[width=.86\textwidth]{figure.pdf}
\caption{Curve: Theorem~\ref{main}. Circles: implied fraction of the table, computed exactly by elimination over $\mathbb F_{499}$ (mean of 140 runs each). Squares: best test accuracy of small networks at $p=97$ after about $2000$ steps (best of three).}\label{fig}\end{figure}
Table~\ref{tab} compares the theorem with exact elimination. Near $\tau_*$ a finite $p$ gives a mixture: each run is either near $0$ or near $q^3$. Figure~\ref{fig} also shows one-hidden-layer networks (256 squared units, one-hot inputs, AdamW with weight decay, about 2000 full-batch steps) at $p=97$. They fit the training data at every size, but in this many steps they reach $99\%$ test accuracy only near $m=19p$ ($20\%$ of the table). With ten times as many steps they reach it near $m=15p$, and get $78$--$87\%$ at $m=12p$. At $m=9.7p$, where the optimum is above $99.9\%$, they stay below $4\%$ in both cases. The numbers depend on the settings: a version with bias terms and PyTorch's default initial weights reached only $62$--$74\%$ at $m=19p$ in $2000$ steps. This is one small experiment, not a statement about all networks.
\begin{table}[h]\centering\begin{tabular}{lcccccc}\toprule
$m/p$ & 2.50 & 2.65 & 2.85 & 3.00 & 3.50 & 5.00\\\midrule
theorem & 0 & 0 & 0.7319 & 0.7835 & 0.8857 & 0.9784\\
$p=97$ & 0.0256 & 0.0660 & 0.6822 & 0.7878 & 0.8864 & 0.9772\\
$p=499$ & 0.0050 & 0.0053 & 0.7277 & 0.7841 & 0.8874 & 0.9789\\
$p=1499$ & 0.0017 & 0.0018 & 0.7292 & 0.7879 & 0.8854 & 0.9780\\\bottomrule
\end{tabular}\caption{Mean implied fraction (140 runs for $p=97,499$; 14 runs for $p=1499$).}\label{tab}\end{table}


\begin{thebibliography}{99}\small
\bibitem{bal} P. Balister, F. Illingworth, A. Scott, Y. Tamitegama, Reconstructing groups, arXiv:2612.23357.
\bibitem{bls} C. Bordenave, M. Lelarge, J. Salez, Matchings on infinite graphs, Probab. Theory Related Fields 157 (2013), 183--208.
\bibitem{coja} A. Coja-Oghlan, A. Erg\"ur, P. Gao, S. Hetterich, M. Rolvien, The rank of sparse random matrices, Random Structures Algorithms 62 (2023), 68--130.
\bibitem{dgm} M. Dietzfelbinger, A. Goerdt, M. Mitzenmacher, A. Montanari, R. Pagh, M. Rink, Tight thresholds for cuckoo hashing via XORSAT, ICALP 2010.
\bibitem{dm} O. Dubois, J. Mandler, The 3-XORSAT threshold, FOCS 2002.
\bibitem{fp} N. Fountoulakis, K. Panagiotou, Sharp load thresholds for cuckoo hashing, Random Structures Algorithms 41 (2012), 306--333.
\bibitem{fm} A. Frieze, P. Melsted, Maximum matchings in random bipartite graphs and the space utilization of cuckoo hash tables, Random Structures Algorithms 41 (2012), 334--364.
\bibitem{gr} B. Green, I. Ruzsa, Freiman's theorem in an arbitrary abelian group, J. London Math. Soc. 75 (2007), 163--175.
\bibitem{gu} Z. Gu, L. Zhao, T. Ma, H. Zhang, W. Su, Y. Cao, Y. Hu, Mapping the solution-set structure of grokking on Latin squares, arXiv:2610.35036.
\bibitem{moh} M. A. Mohamadi, Z. Li, L. Wu, D. J. Sutherland, Why do you grok? A theoretical analysis of grokking modular addition, ICML 2024, arXiv:2407.12332.
\bibitem{power} A. Power, Y. Burda, H. Edwards, I. Babuschkin, V. Misra, Grokking: generalization beyond overfitting on small algorithmic datasets, arXiv:2201.02177.
\bibitem{tv} T. Tao, V. Vu, Additive Combinatorics, Cambridge Univ. Press, 2006.
\bibitem{xu} S. Xu, Rank and arithmetic structure of random Latin-host incidence matrices, Zenodo, version 1 (25 October 2026), doi:10.5281/zenodo.23643869; version 2 (16 December 2026), doi:10.5281/zenodo.25266565.
\end{thebibliography}
\end{document}